\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,xcolor,tikz,hyperref}
\usetikzlibrary{patterns}
\hypersetup{colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,pdftitle={The exact spectral gap of the n x n x n Rubik's Cube walk for odd n},pdfauthor={Dmitri Poddubny}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\gap}{\operatorname{gap}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\ct}{\operatorname{ct}}
\newcommand{\two}{\mathbf 2}
\newcommand{\zero}{\mathbf 0}
\newcommand{\Lin}{L_{\mathrm{in}}}
\newcommand{\Lout}{L_{\mathrm{out}}}

\title[The exact spectral gap for odd $n$]{The exact spectral gap of the $n\times n\times n$ Rubik's Cube walk for odd $n$}
\author{Dmitri Poddubny}
\thanks{ORCID: \href{https://orcid.org/0009-0006-5416-1477}{0009-0006-5416-1477}}
\date{Preprint, version 1.1, January 2027}

\begin{document}

\begin{abstract}
At each step a random slice of the $n\times n\times n$ Rubik's Cube, other than the three middle slices, is turned by $90^\circ$, $180^\circ$ or $270^\circ$ with equal probability. We prove that for every odd $n\ge3$ the spectral gap of this walk is exactly
\[
  \frac{2}{9(n-1)} .
\]
The gap measures how fast the walk forgets where it started; one of the functions that are forgotten most slowly depends on a single middle edge. Together with the value $2(5-\sqrt{13})/(9n)$ for even $n$, proved in an earlier paper, this determines the gap for all $n$ and confirms a conjecture of the author. In particular, $n$ times the gap has two different limits, $0.3098\ldots$ along the even $n$ and $\frac29$ along the odd $n$. The earlier paper reduced the odd case to the $5\times5\times5$ cube and left one family of representations open. There no margin is left: the six outer slices alone give exactly the extremal value on some functions, and they do not affect some other functions at all. We show that a symmetry keeps these two kinds of functions apart: three commuting rotations of the edge pieces, each by two parallel slices that turn together, act on them by different characters. What remains are finitely many inequalities, most of them about eight pieces at a time. They are verified by computer, in exact arithmetic or in floating point with proved error bounds.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Result}
Let $n\ge3$ be odd. A \emph{slice} is one of the $n$ layers of the cube perpendicular to one of its three axes. We hold the cube by its three middle slices, which are never turned; the other $N=3(n-1)$ slices can be turned about their axes. Let $G_n$ be the group generated by the quarter turns $g_s$ of the slices $s$, acting on the stickers, which we regard as distinct. One step of the walk chooses a slice uniformly, and then one of its three turns uniformly. Let $\gap_n$ be $1$ minus the second largest eigenvalue of the transition operator on $\ell^2(G_n)$. With
\[
  E_s=\tfrac14(1+g_s+g_s^2+g_s^3),\qquad L=\sum_s(1-E_s)
\]
the transition operator is $1-\frac4{3N}L$. So $\gap_n=\frac{4m(n)}{3N}$, where $m(n)$ is the smallest nonzero eigenvalue of $L$ on $\ell^2(G_n)$. All eigenvalues of the transition operator are at least $-\frac13$, so the gap says how fast the walk forgets where it started: for every function on the cube, the difference between its expected value after $k$ steps and its average over all states shrinks, in mean square over the starting state, at least like $(1-\gap_n)^k$. It does not give the number of turns needed to scramble the cube (Section~\ref{sec:related}).

\begin{theorem}\label{thm:odd}
For every odd $n\ge3$ we have $m(n)=\frac12$. Equivalently, $\gap_n=\dfrac2{9(n-1)}$.
\end{theorem}

For $n=3$ this is the value $\frac19$ found in \cite{Qu26,Pod27}. For even $n$ we have $m(n)=\frac{5-\sqrt{13}}2$ by \cite{Pod27c}. So the conjecture of \cite{Pod27b} holds for all $n$:

\begin{corollary}
\[
  \gap_n=\frac{2(5-\sqrt{13})}{9n}\quad(n\ge2\text{ even}),\qquad\gap_n=\frac2{9(n-1)}\quad(n\ge3\text{ odd}).
\]
\end{corollary}

In particular, $n\gap_n$ has two different limits: $\frac{2(5-\sqrt{13})}9=0.3098\ldots$ along the even $n$ and $\frac29=0.2222\ldots$ along the odd $n$. That both limits exist was proved in \cite{LeanRepo}; their values, and whether they are different, were stated there as an open problem. So for large $n$ the odd cubes relax more slowly: from $n=7$ on, an odd cube has a smaller gap than the next larger even cube. Their slowest functions live on pieces that even cubes do not have: a middle edge (E in Figure~\ref{fig:pieces}), or for $n\ge5$ also a centre next to the middle of a face (T).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=6.3mm,y=6.3mm]
\footnotesize
\foreach \r/\row in {0/{C,W,E,W,C},1/{W,X,T,X,W},2/{E,T,F,T,E},3/{W,X,T,X,W},4/{C,W,E,W,C}}{
  \foreach \k [count=\c from 0] in \row {
    \def\s{white}
    \if\k C\def\s{black!32}\fi \if\k W\def\s{black!10}\fi \if\k E\def\s{black!22}\fi
    \filldraw[fill=\s,draw=black!60] (\c,-\r) rectangle +(1,-1);
    \node at (\c+0.5,-\r-0.5) {\if\k F$\times$\else\k\fi};}}
\foreach \d [count=\c from 0] in {1,2,0,2,1} {\node at (\c+0.5,0.45) {$\d$}; \node at (-0.45,-\c-0.5) {$\d$};}
\node[anchor=west] at (-0.9,1.25) {depth of the slice};
\foreach \l/\t [count=\i from 0] in {C/{corner (8)},E/{middle edge (12)},W/{wing (24)},X/{centre $(2,2)$ (24)},T/{centre $(2,0)$ (24)},$\times$/{face centre, fixed}}
  {\node at (5.75,-0.45-0.82*\i) {\l}; \node[anchor=west] at (6.05,-0.45-0.82*\i) {\t};}
\begin{scope}[shift={(13.2,-4.6)},x={(4.7mm,-1.8mm)},y={(3.0mm,2.3mm)},z={(0mm,5.0mm)}]
  \fill[black!32] (0,0,4)--(5,0,4)--(5,5,4)--(5,5,5)--(0,5,5)--(0,0,5)--cycle;
  \fill[black!16] (0,0,3)--(5,0,3)--(5,5,3)--(5,5,4)--(5,0,4)--(0,0,4)--cycle;
  \fill[pattern=north east lines,pattern color=black!45] (0,0,2)--(5,0,2)--(5,5,2)--(5,5,3)--(5,0,3)--(0,0,3)--cycle;
  \foreach \i in {0,...,5} {\draw[black!65,thin] (\i,0,0)--(\i,0,5)--(\i,5,5); \draw[black!65,thin] (0,0,\i)--(5,0,\i)--(5,5,\i); \draw[black!65,thin] (5,\i,0)--(5,\i,5)--(0,\i,5);}
  \node[anchor=west] at (5.1,5,4.5) {outer slice}; \node[anchor=west] at (5.1,5,3.5) {inner slice}; \node[anchor=west] at (5.1,5,2.5) {middle slice};
\end{scope}
\end{tikzpicture}
\caption{The $5\times5\times5$ cube. Left: one face. The numbers are the depths of the slices that cut the face: $1$ for the outer slices, $2$ for the inner slices, $0$ for the middle slices. In brackets: the number of pieces of each kind on the whole cube. Right: the outer and the inner slice of one side. There are six of each, and a step of the walk turns one of these twelve slices. The middle slices are never turned.}\label{fig:pieces}
\end{figure}

The upper bound $m(n)\le\frac12$ is easy \cite{Pod27b}: only the six outer slices move the middle edges, so on functions of these edges $L$ is the same operator for all odd $n$, and it has the eigenvalue $\frac12$ for $n=3$. The theorem says that no function on the cube decays more slowly. The same value holds for the cube with ordinary colours: its walk is a quotient of ours, and the colours show where each middle edge is and how it is turned. The proof of the lower bound continues \cite{Pod27c}. We use its reduction to $n=5$, one of its computer-assisted bounds and its method of gluing slices; Section~\ref{sec:setup} recalls them.

\subsection{The idea in words}\label{sec:idea}

\emph{What has to be shown.} Think of a function $f$ on the states of the cube, with mean zero, as something that can be read off a scrambled cube, for example the place of one particular piece. Turn a slice $s$ by $0^\circ$, $90^\circ$, $180^\circ$ or $270^\circ$ with equal probability. Then $f$ is blurred: it is replaced by its average $E_sf$. (In the walk itself the slice always moves. This changes only the scale, by the factor $\frac43$ above.) Add up, over all slices, the share of $\|f\|^2$ that is destroyed in this way. We call this sum the \emph{loss} of $f$; it is $\langle f,Lf\rangle/\|f\|^2$. The theorem says that the loss is never smaller than $\frac12$. Some functions of the position and orientation of a single middle edge have loss exactly $\frac12$.

\emph{Two teams of slices.} It is enough to study the $5\times5\times5$ cube, because in a larger cube all other slices can be tied to the outer ones \cite{Pod27c}. The $5\times5\times5$ cube has six outer slices and, next to them, six inner slices, and the loss is the outer loss plus the inner loss. For most functions one of the two teams alone causes a loss of at least $\frac12$. The difficult functions are those that one team does not see at all. Here is an example. Each of the twelve edges of the cube consists of three pieces: a middle edge and, on its two sides, two wings. We call the two wings of an edge \emph{partners}. An outer slice moves whole edges, so partners stay partners. A function that depends only on who is whose partner therefore has outer loss $0$: it is \emph{invisible} to the outer slices. An inner slice takes one wing from each of four parallel edges and separates partners (Figure~\ref{fig:slab}(b)). So here the inner slices must do all the work.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=6.9mm,y=7.2mm,wing/.style={draw,circle,inner sep=0pt,minimum size=5mm,font=\footnotesize},low/.style={wing,fill=black!18}]
\footnotesize
\begin{scope}[shift={(-6.9,-0.2)},x={(3.1mm,-1.2mm)},y={(2.1mm,1.55mm)},z={(0mm,3.3mm)}]
  \fill[black!18] (0,0,1)--(5,0,1)--(5,5,1)--(5,5,2)--(5,0,2)--(0,0,2)--cycle;
  \draw[black!60] (0,0,1)--(5,0,1)--(5,5,1) (0,0,2)--(5,0,2)--(5,5,2) (0,0,3)--(5,0,3)--(5,5,3) (0,0,4)--(5,0,4)--(5,5,4);
  \draw[black!60] (0,0,0)--(5,0,0)--(5,5,0) (0,0,5)--(5,0,5)--(5,5,5)--(0,5,5)--cycle;
  \draw[very thick] (0,0,0)--(0,0,5) (5,0,0)--(5,0,5) (5,5,0)--(5,5,5); \draw[very thick,dashed] (0,5,0)--(0,5,5);
  \node[above left,inner sep=1pt] at (0,0,5) {$1$}; \node[below,inner sep=2pt] at (5,0,0) {$2$}; \node[above right,inner sep=1pt] at (5,5,5) {$3$}; \node[above,inner sep=2pt] at (0,5,5) {$4$};
\end{scope}
\newcommand{\panel}[4]{\begin{scope}[xshift=#1]
  \foreach \i in {0,1,2,3} {\draw[black!45,rounded corners=2.2mm] (\i-0.45,-0.5) rectangle (\i+0.45,2.35); \draw[black!45] (\i-0.17,0.755) rectangle (\i+0.17,1.095);}
  \foreach \t [count=\i from 0] in {#2} {\node[wing] at (\i,1.85) {$\t$};}
  \foreach \t [count=\i from 0] in {#3} {\node[low] at (\i,0) {$\t$};}
  \node[align=center] at (1.5,-1.75) {#4};
\end{scope}}
\newcommand{\turn}[2]{\begin{scope}[xshift=#1] \draw[->,semithick,rounded corners=1mm] (3.5,#2) -- (3.85,#2) -- (3.85,#2+0.72) -- (-0.85,#2+0.72) -- (-0.85,#2) -- (-0.5,#2); \end{scope}}
\node[anchor=east,align=right] at (-0.6,1.85) {upper\\row}; \node[anchor=east,align=right] at (-0.6,0) {lower\\row};
\panel{0mm}{1,2,3,4}{1,2,3,4}{(a) start:\\partners together}
\panel{40mm}{4,1,2,3}{1,2,3,4}{(b) the upper inner slice:\\partners separated}
\panel{80mm}{4,1,2,3}{4,1,2,3}{(c) joint turn:\\partners together}
\turn{40mm}{1.85}
\turn{80mm}{1.85}
\begin{scope}[yscale=-1]\turn{80mm}{0}\end{scope}
\end{tikzpicture}
\caption{The four vertical edges of the cube, unrolled into a row; on the cube, edge $4$ is next to edge $1$. Each box is an edge with its middle edge (square) and its two wings (circles); equal numbers mark partners. The upper wings lie in one inner slice and the lower wings, drawn grey, in the other one, which is grey on the cube. (b) A quarter turn of the upper inner slice moves the upper row by one place. (c) A joint turn moves both rows; partners stay together, but they have left their middle edges, which do not move.}\label{fig:slab}
\end{figure}

\emph{Why there seemed to be no room.} A general function is a mixture of an invisible and a visible part. The inner slices make the two parts interact, and a mixture can have a smaller loss than either part. The usual remedy is a margin: if the outer loss of the visible part is well above $\frac12$, the excess pays for the interaction. For almost all visible functions the outer loss is indeed at least $0.6219$, by a computer-assisted bound of \cite{Pod27c}. But there are exceptions. Consider the functions that follow a single wing, see only on which edge it sits and at which end, and take opposite values at the two ends. They are visible, and some of them have outer loss exactly $\frac12$. We call these the \emph{record holders}. They have no margin at all.

\emph{Why the two never meet.} Turn the two inner slices of one axis together, in the same direction, but let only the wings move and leave the centres in place (Figure~\ref{fig:slab}(c)). We call this a \emph{joint turn}; it is not a move of the walk. It carries the eight wings of four parallel edges around the axis, and partners stay together. There are three joint turns, one for each axis, and they commute, because they move different wings. On the wings a joint turn does nothing that the outer slices could not do: a suitable sequence of outer turns produces the same rearrangement. So a function that no outer turn changes is not changed by a joint turn either.

Four joint turns of one axis do nothing. So every function is a sum of functions that this joint turn only multiplies by a number, $1$, $i$, $-1$ or $-i$; and since the joint turns commute, this can be done for all three at once. We call the three numbers the \emph{factors} of such a function. Invisible functions have the factors $(1,1,1)$.

Record holders do change: each of them is a sum of functions with the factors $(w,1,1)$, $(1,w,1)$ or $(1,1,w)$, where $w\in\{i,-1,-i\}$ (Lemma~\ref{lem:low}). Since $w\ne1$, no part of a record holder has the factors of an invisible function.

The inner slices commute with the joint turns. Hence they cannot make two functions interact that have different factors, just as the even and the odd vibrations of a symmetric string do not mix. The outer slices do not all commute with the joint turns. But we use them only through a lower bound for the outer loss, and this bound does commute with the joint turns (Lemma~\ref{lem:X}). (For functions that also involve the middle edges we let the four middle edges travel with their wings; this still commutes with the inner slices, because they do not touch the middle edges.)

So the problem splits into easier ones, one for each triple of factors (Figure~\ref{fig:sectors}). For every triple other than $(1,1,1)$ there are no invisible functions, though there may be record holders; there the outer loss alone is at least $\frac12$, and nothing is left to prove. For $(1,1,1)$ there are invisible functions but no record holders; there every function orthogonal to the invisible ones has outer loss at least $0.6219$, a margin of about $0.12$. Whether this margin pays for the interaction is decided by one number $K$ for each type of function, and the condition is $K\le1$ (Lemma~\ref{lem:crit}). Two types need a separate argument: for one of them $K>1$ (the shape $(22,2)$ in Section~\ref{sec:one}), and for the other one a simpler argument is available (the shape $(23,1)$ in case (6) of Section~\ref{sec:cases}).

\emph{The role of the centres.} Each of the twelve slices also carries a ring of four centres $(2,0)$ (Figure~\ref{fig:pieces}). A turn of the ring can multiply a function by $1$, $i$, $-1$ or $-i$. This factor can cancel the factor that the same turn produces on the other pieces, and then the slice does not blur the function at all. So ``invisible'' has to be understood with these factors included, and the argument must work for each of the $4^6$ choices of the six factors of a team. One choice matters most. Let $\sigma$ be the function that changes its sign with every quarter turn of an outer slice; it is the parity of the permutation of the twelve edges. If all six outer rings contribute the factor $-1$, then $\sigma$ times an invisible function is invisible again, and $\sigma$ times a record holder is a record holder again. On the wings a joint turn does the same as an odd number of outer quarter turns, so multiplication by $\sigma$ changes the sign of all three factors:
\begin{center}
\begin{tabular}{lcl}
invisible functions: & $(1,1,1)$ & or $(-1,-1,-1)$,\\
record holders: & $(w,1,1)$ & or $(-w,-1,-1)$, with $w$ or $-w$ in any of the three places.
\end{tabular}
\end{center}
Still no triple occurs in both lines. The argument works for all choices of the factors, because neither the lower bound for the outer loss nor the joint turns depend on them. This was the case left open in \cite{Pod27c}.

\emph{Why the computation is small.} Inner slices of different axes move different wings, eight for each axis. So most of the decisive numbers can be computed from tables for eight pieces, that is, for the symmetric group $S_8$. Only the functions that involve the corners need large matrices. For them the outer slices alone are sufficient.

\emph{What is new.} The joint turns already occur in \cite{Pod27c}, in Section~8 and Appendix~D, where they give weaker bounds or are used only without factors from the rings. New here are the separation of the record holders as an operator inequality for all exceptional factors (Lemma~\ref{lem:low}), the resulting lower bound $X$ that does not depend on the factors (Lemma~\ref{lem:X}), the reduction of the numbers $K$ to tables for $S_8$ (Lemma~\ref{lem:types}), the linear programs of Section~\ref{sec:marked}, and the estimate \eqref{eq:worst} for nontrivial corners, which also corrects a remark in \cite[Section~9]{Pod27c}. Gluing, the comparison of two gluings and the method for large matrices are taken from \cite{Pod27c}.

\emph{Organisation.} Section~\ref{sec:setup} recalls the setting and what we use from \cite{Pod27c}. Section~\ref{sec:low} contains the new idea; Table~\ref{tab:dict} there translates the words of this subsection into symbols. Section~\ref{sec:cases} states four propositions and derives Theorem~\ref{thm:odd} from them; Figure~\ref{fig:tree} is a map of the cases. Sections~\ref{sec:one}--\ref{sec:corners} prove the propositions. Appendix~\ref{app:round} lists all computations and bounds their rounding errors.

\subsection{What is proved by computer}
Table~\ref{tab:comp} in Appendix~\ref{app:round} lists the finite computations. There are two kinds. The spherical functions, the tables for $S_8$ and all inequalities of Sections~\ref{sec:one} and~\ref{sec:centres}, except the one for the shape $(22,2)$, are computed and checked in \emph{exact} rational arithmetic. The others are computed in \emph{floating point}, and the rounding errors are bounded. Bounds from linear programs are certified by evaluating a dual vector, so the solver need not be trusted. Matrix inequalities are proved by a Cholesky factorization whose residual is computed afterwards, so the library need not be trusted either. The bounds for nontrivial corners (Section~\ref{sec:corners}) come from two independent programs for large matrices, both with the method of \cite{Pod27,Pod27c}; the proof rests on the one that was written by the AI model Astra and has its own error analysis, and our program is an independent confirmation. The numbers $K$ must be at most $1$; the largest bound for them is $0.99444$, in \eqref{eq:tentwo}, and that one is proved by hand and in exact arithmetic. The proofs have been refereed by AI models but not yet by a human specialist.

\subsection{What is verified in Lean}\label{sec:lean}
Three steps in which a logical mistake would be easy to overlook are formalized in Lean~4 with Mathlib: Lemma~\ref{lem:low}(2) for the action of the slices on the $24$ wings, the criterion of Lemma~\ref{lem:crit}, and the estimate \eqref{eq:worst} for the worst distribution of weights over the corners, together with an example which shows that the average distribution is not sufficient. The formal proofs use only the standard axioms. The formal statements are about explicit matrices and about abstract operators. What connects them with the cube is not formalized: the bound (T1), the numbers $K$, the tables, the representation theory and the reduction to $n=5$.

\subsection{Related work}\label{sec:related}
For $n=3$ see \cite{Qu26,Pod27}. The order $1/n$ of the gap was proved in \cite{LeanRepo}, and another Lean proof of this order is in \cite{OMA}. The existence of the two limits of $n\gap_n$ is also from \cite{LeanRepo}. The conjecture is from \cite{Pod27b}, and even $n$ are treated in \cite{Pod27c}, where also $m(n)\ge0.1972$ was proved for odd $n$. Cutoff at a time of order $n^2/\log n$ was proved by Hough \cite{Hough26} for quarter turns of all $3n$ slices, and by Long \cite{Long27} for uniform turns of all $3n$ slices of the cube with ordinary colours. So for large $n$ one should not expect the gap to determine the mixing time.

\section{Setup}\label{sec:setup}
This section fixes the notation and collects what we take from \cite{Pod27c}: the reduction to the $5\times5\times5$ cube, the description of the twelve slices as permutations, three facts called (T1), (M3) and (G), and the list of ``lines''. Nothing in it is new. A reader who accepts these statements can follow Sections~\ref{sec:low} and~\ref{sec:cases} without \cite{Pod27c}.

\subsection{Reduction to \texorpdfstring{$n=5$}{n=5}}
Let $n=2M+1\ge5$. A slice has the depth $d$ if it is the $d$-th layer counted from the nearer face, so the outer slices have the depth $1$; the middle slices get the depth $0$. There are six slices of each depth $1,\dots,M$, one on each side $a\in\{x^+,x^-,y^+,y^-,z^+,z^-\}$; $\bar a$ is the side opposite to $a$. The orbits of pieces are the $8$ corners, the $12$ middle edges, $24$ wings for each depth $j\ge2$, $24$ centres $(i,j)$ for each ordered pair $i,j\ge2$, which have the depths $i$ and $j$ from two adjacent sides, and $24$ centres $(i,0)$ for each $i\ge2$. Every irreducible representation of $G_n$ occurs in the restriction of a tensor product $V$ of irreducible representations $\kappa$ of $\Z_3\wr S_8$ on the corners, $\varepsilon$ of $H=\Z_2\wr S_{12}$ on the middle edges, and one representation of $S_{24}$ for each other orbit; we write $\eta_i$ for the one on the centres $(i,0)$.

\begin{proposition}[{\cite[Section~8, Cases 1--3]{Pod27c}}]\label{prop:reduce}
\begin{enumerate}
\item If all $\eta_i$ are one-dimensional, then $L\ge\frac12$ on the orthogonal complement of the $G_n$-invariant vectors of $V$.
\item If $\dim\eta_i>1$ for some $i$, then $L\ge\frac12$ on $V$ follows from $L\ge\frac12$ on all representations
\begin{equation}\label{eq:V}
  V=\kappa\otimes\varepsilon\otimes\lambda\otimes\mu\otimes\eta,\qquad\dim\eta>1,
\end{equation}
of the $5\times5\times5$ cube with irreducible factors on the corners, the middle edges, the wings, the centres $(2,2)$ and the centres $(2,0)$.
\end{enumerate}
\end{proposition}
Part (1) uses the theorem for even $n$: if $\varepsilon$ is one-dimensional too, all these signs can be moved to the other factors, and $V$ occurs for an even cube; if not, we glue all slices of one side together and use the theorem for $n=3$. In part (2) all slices of a depth different from $i$ are glued to the outer slices, in the sense of Section~\ref{sec:facts}; this leaves two depths. So from now on $n=5$ and $V$ is as in \eqref{eq:V}. We write $L=\Lout+\Lin$ for the sums over the six outer and the six inner slices.

\subsection{How the slices act}
We describe a sticker by mutually orthogonal sides. For a wing these are $(f,g,h)$: $f$ is the face that carries the sticker, $g$ is the other face at the same edge of the cube, and $h$ is the side from which the wing has the depth $2$. Of the two stickers of a wing we take the one for which $(f,g,h)$ is right-handed. For a centre $(2,2)$ we take the right-handed triple $(f,g,h)$ of its face $f$ and the two sides $g,h$ from which it has the depth $2$, and for a centre $(2,0)$ the pair $(f,g)$ of its face $f$ and the side $g$ from which it has the depth $2$. The outer slice at $a$ rotates the wings with $a\in\{f,g\}$, the centres $(2,2)$ with $f=a$ and the centres $(2,0)$ with $f=a$; the inner slice at $a$ rotates the wings with $h=a$, the centres $(2,2)$ with $a\in\{g,h\}$, and the centres $(2,0)$ with $g=a$. Hence:
\begin{itemize}
\item on the wings the outer slices act as the six faces of the $3\times3\times3$ cube act on the $24$ stickers of its edges, and the inner slices by six disjoint $4$-cycles $C_a$;
\item on the centres $(2,2)$ the roles are exchanged;
\item on the centres $(2,0)$ both the outer and the inner slices act by six disjoint $4$-cycles, $b_a$ and $c_a$;
\item on the corners and middle edges the inner slices act trivially.
\end{itemize}
The $24$ edge stickers of the $3\times3\times3$ cube form $12$ pairs, which we call \emph{blocks}. On the wings a block is a pair of partners. $H=\Z_2\wr S_{12}$ is the stabilizer of this perfect matching in $S_{24}$. Let $H_0\subset H$ be the subgroup of total flip $0$; it is generated by the six faces of the $3\times3\times3$ cube. Irreducible representations of $H$ are labelled by pairs $(\alpha|\beta)$ of partitions with $|\alpha|+|\beta|=12$; a dash denotes the empty partition. On $H_0$ we have $(\alpha|\beta)\cong(\beta|\alpha)$, so we often name only one of the two. If $\alpha\ne\beta$ the restriction to $H_0$ is irreducible, and $(\alpha|\alpha)$ splits into two inequivalent halves. The one-dimensional representations of $H_0$ are the trivial one, $(12|-)$, and the sign of the permutation of the twelve blocks, $(1^{12}|-)$, on which every face acts by $-1$.

For a unitary $g$ with $g^4=1$ let $E(g)$ be the projection onto its fixed vectors. For a representation $W$ of $H_0$, or of the group $G_3$ of the $3\times3\times3$ cube, with the faces $F_a$, and for $\chi\in\Z_4^6$, put
\[
  L^\chi(W)=\sum_a\bigl(1-E(i^{\chi_a}F_a)\bigr),\qquad\zero=(0,0,0,0,0,0),\quad\two=(2,2,2,2,2,2).
\]
This operator appears when $F_a$ also acts on another space by the scalar $i^{\chi_a}$, for example on a ring of centres. Let $N(\chi)$ be the number of nonzero entries of $\chi$; it is the value of $L^\chi$ on the trivial representation.
Since a face is an odd permutation of the twelve edges, tensoring with the sign of $H_0$ replaces $\chi$ by $\chi+\two$. Let $P_\psi$ be the joint spectral projections of the commuting outer slices on $\mu\otimes\eta$, where the slice at $a$ has the eigenvalue $i^{\psi_a}$, and $P_\chi$ those of the inner slices on $\lambda\otimes\eta$. Then
\begin{equation}\label{eq:sum}
  \Lout=\sum_\psi L^\psi(\kappa\otimes\varepsilon\otimes\lambda)\otimes P_\psi^{\mu\otimes\eta},\qquad
  \Lin=\sum_\chi L^\chi(\mu)\otimes P_\chi^{\lambda\otimes\eta}.
\end{equation}

\subsection{Three facts, and gluing}\label{sec:facts}
We shall use three facts. Put
\[
  c=0.622-3\cdot10^{-5}=0.62197,\qquad c'=0.698-3\cdot10^{-5}=0.69797 .
\]
\begin{itemize}
\item[(T1)] \cite[Proposition~2.1, computer]{Pod27c} If $(\alpha|\beta)$ has dimension larger than one, then $L^\chi(\alpha|\beta)\ge c$ for all $\chi$, and $L^\chi(\alpha|\beta)\ge c'$ for $\chi\in\{\zero,\two\}$, with the following exceptions: $(11|1)$ for $\chi=\zero$ and for the six $\chi$ with one entry $2$ and five entries $0$, and $(1^{11}|1)$ for these seven $\chi$ shifted by $\two$. We call these $\chi$ \emph{exceptional}. (The certified numbers in \cite{Pod27c} are $0.622$ and $0.698$; as there, we subtract $3\cdot10^{-5}$ for rounding errors.)
\item[(M3)] \cite{Qu26,Pod27} In every unitary representation of the group $G_3$ of the $3\times3\times3$ cube we have $L^{\zero}\ge\frac12$ on the orthogonal complement of the invariant vectors.
\item[(G)] \cite[Lemma~3.1]{Pod27c} For commuting unitaries $g,g'$ with $g^4=g'^4=1$ we have $(1-E(g))+(1-E(g'))\ge1-E(gg')$. Indeed, in a common eigenbasis the left-hand side is at least $1-E(g)E(g')$, and a vector that is fixed by $g$ and by $g'$ is fixed by $gg'$.
\end{itemize}
The numbers
\[
  \delta=c-\tfrac12=0.12197,\qquad\delta'=c'-\tfrac12=0.19797
\]
are the margins above $\frac12$. (In \cite{Pod27c} the letter $\delta$ denotes the allowance $3\cdot10^{-5}$.)

We say that two commuting slices are \emph{glued} if their two terms in $L$ are replaced by the one term $1-E(gg')$ of their product, so that they turn only together. By (G), gluing can only decrease $L$: a lower bound for the glued operator is a lower bound for $L$. If we glue each inner slice to the outer slice on the same side, the six products act as the faces of the $3\times3\times3$ cube (Figure~\ref{fig:glue}): on the wings and the centres $(2,2)$ as on the corner stickers, and on the centres $(2,0)$ as on the edge stickers \cite[Lemma~3.2 and Section~8]{Pod27c}. So by (G) $L$ is at least the operator $L^{\zero}$ of a representation of $G_3$. Hence by (M3):
\begin{itemize}
\item[(G3)] If this representation of $G_3$ on $V$ has no invariant vector, then $L\ge\frac12$ on $V$.
\end{itemize}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=7.4mm,y=7.4mm]
\footnotesize
\newcommand{\layers}[1]{\begin{scope}[yshift=#1]
  \fill[black!32] (0,0) rectangle (1,0.8) (4,0) rectangle (5,0.8); \fill[black!14] (1,0) rectangle (2,0.8) (3,0) rectangle (4,0.8);
  \fill[pattern=north east lines,pattern color=black!45] (2,0) rectangle (3,0.8);
  \foreach \i in {0,...,4} {\draw[black!65] (\i,0) rectangle +(1,0.8);}
\end{scope}}
\newcommand{\arc}[4]{\draw[thick] (#1+0.5,#3+0.8) -- (#1+0.5,#3+0.8+#4) -- (#2+0.5,#3+0.8+#4) -- (#2+0.5,#3+0.8); \fill (#1+0.5,#3+0.8) circle (1.1pt) (#2+0.5,#3+0.8) circle (1.1pt);}
\layers{0mm}\layers{-14.8mm}\layers{-29.6mm}
\arc{0}{1}{0}{0.22}\arc{3}{4}{0}{0.22}
\arc{0}{3}{-2}{0.22}\draw[thick] (1.5,-2)--(1.5,-2.22)--(4.5,-2.22)--(4.5,-2); \fill (1.5,-2) circle (1.1pt) (4.5,-2) circle (1.1pt);
\arc{1}{3}{-4}{0.22}
\node[anchor=west] at (5.25,0.4) {first gluing}; \node[anchor=west] at (5.25,-1.6) {second gluing (Section~\ref{sec:centres})}; \node[anchor=west] at (5.25,-3.6) {joint turn (Section~\ref{sec:low})};
\foreach \t [count=\i from 0] in {outer,inner,middle,inner,outer} {\node[rotate=45,anchor=north east,inner sep=1pt,font=\scriptsize] at (\i+0.65,-4.1) {\t};}
\begin{scope}[shift={(13.2,0.75)},x=6.3mm,y=6.3mm]
  \foreach \r/\row in {0/{C,W,E,W,C},1/{W,X,T,X,W},2/{E,T,F,T,E},3/{W,X,T,X,W},4/{C,W,E,W,C}}{
    \foreach \k [count=\c from 0] in \row {\def\s{white} \if\k C\def\s{black!32}\fi \if\k W\def\s{black!10}\fi \if\k E\def\s{black!22}\fi
      \filldraw[fill=\s,draw=black!35] (\c,-\r) rectangle +(1,-1); \node at (\c+0.5,-\r-0.5) {\if\k F$\times$\else\k\fi};}}
  \foreach \i in {0,2,3,5} {\draw[very thick] (\i,0)--(\i,-5) (0,-\i)--(5,-\i);}
\end{scope}
\end{tikzpicture}
\caption{Turning two parallel slices together. Left: the five layers of one axis, seen from the side, and the three ways of coupling them that occur in the proof. In the two gluings the coupled slices are replaced by their product; this can only decrease $L$. The first gluing couples each inner slice with the outer slice next to it, the second one with the outer slice of the opposite side. The joint turn is not a gluing but a symmetry: on the wings it commutes with all inner slices. Right: a face after the first gluing. The cube has become a $3\times3\times3$ cube with thick outer layers. The wings and the centres $(2,2)$ lie in its corner pieces, the centres $(2,0)$ in its edge pieces.}\label{fig:glue}
\end{figure}

Finally we need the \emph{lines} of \cite[Lemma~4.2]{Pod27c}. We call a partition $\nu$ of $24$ a \emph{shape} and use the same letter for the irreducible representation of $S_{24}$ that it labels. Let $\dim\nu>1$. If all rows or all columns of $\nu$ are even, $\nu$ contains unit vectors $\Omega$ that are fixed by $H_0$; they span a line, or a plane for the $11$ shapes with both properties. We say that $\nu$ contains $\Omega$. There are $30$ other shapes that contain a line $\Omega^-$ on which $H_0$ acts by the sign. No other $\nu$ contains a one-dimensional representation of $H_0$. Shapes with $\Omega$ do not contain $(11|1)$. The vectors $\Omega$ and $\Omega^-$ are the invisible functions of Section~\ref{sec:idea}.

\section{The eigenvectors with eigenvalue \texorpdfstring{$\frac12$}{1/2} are in a different sector}\label{sec:low}
This section contains the new idea. It gives an operator $X$ that bounds the outer slices from below for all $\chi$ at once (Lemma~\ref{lem:X}), and a criterion, $K\le1$, for the inequality $X+N_s\ge\frac12$, where $N_s$ stands for the inner slices (Lemma~\ref{lem:crit}). Table~\ref{tab:dict} connects the words of Section~\ref{sec:idea} with the symbols.

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{>{\raggedright\arraybackslash}p{5.2cm}>{\raggedright\arraybackslash}p{9.2cm}}
\toprule
Section~\ref{sec:idea} & Sections~\ref{sec:setup} and~\ref{sec:low}\\
\midrule
loss, outer loss, inner loss of $f$ & $\langle f,Lf\rangle$, $\langle f,\Lout f\rangle$, $\langle f,\Lin f\rangle$ for $\|f\|=1$\\
factors from the rings of centres & the entries of $\psi$, $\chi$ or $s$ in $\Z_4^6$\\
partners & the two elements of a block\\
invisible functions & vectors on which $H_0$ acts trivially ($\Omega$, range of $Q_0$) or by the sign ($\Omega^-$, range of $Q_2$)\\
record holders & eigenvectors of $L^\chi(11|1)$ and $L^\chi(1^{11}|1)$ with eigenvalue $\frac12$; they lie in the range of $P'$\\
joint turn of an axis & $z_a$\\
the three factors of a function & its sector $(k_x,k_y,k_z)$; the factors are $i^{k_x},i^{k_y},i^{k_z}$\\
margin & $\delta=c-\frac12$\\
the number $K$ & $K_0$ and $K_2$ in Lemma~\ref{lem:crit}\\
\bottomrule
\end{tabular}
\medskip
\caption{From words to symbols.}\label{tab:dict}
\end{table}

For an axis with the sides $a,\bar a$ let
\[
  z_a=C_aC_{\bar a}^{-1}
\]
be the product of the inner slice at $a$ and the inverse of the inner slice at $\bar a$, acting on the wings. Both turn in the same direction in space. So $z_a$ rotates the four blocks that are parallel to the axis, and $z_a\in H_0$. We write $z_x,z_y,z_z$ for $z_{x^+},z_{y^+},z_{z^+}$. They commute with each other and with all $C_b$. In a representation $W$ of $H_0$, the \emph{sector} $(k_x,k_y,k_z)\in\Z_4^3$ is the space on which $z_x,z_y,z_z$ have the eigenvalues $i^{k_x},i^{k_y},i^{k_z}$, that is, the isotypic component of a character of the group $\Z_4^3$ that they generate. The trivial representation lies in the sector $(0,0,0)$. Each $z_a$ is a $4$-cycle on the blocks, so the sign lies in the sector $(2,2,2)$.

The representation $(11|1)$ is the space of odd functions on the $24$ wings, that is, functions that change their sign if the two elements of a block are exchanged.

\begin{lemma}[part (2): exact computation, checked in Lean]\label{lem:low}
\begin{enumerate}
\item The sectors of $(11|1)$ are $(k,0,0)$, $(0,k,0)$ and $(0,0,k)$, $k\in\Z_4$.
\item Let $P_0$ be the projection of $(11|1)$ onto the sector $(0,0,0)$. For the seven exceptional $\chi$ of \textup{(T1)} we have $L^\chi(11|1)\ge\frac12+\frac12P_0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) For each block $e$ let $d_e$ be the function that is $1$ on the wing at the positive end of $e$, $-1$ on the wing at the other end, and $0$ elsewhere. These twelve functions are a basis of $(11|1)$. $z_x$ permutes the four functions $d_e$ with $e$ parallel to the $x$-axis cyclically, so it has the eigenvalues $1,i,-1,-i$ on their span, and it fixes the other eight. The same holds for $z_y$ and $z_z$.

(2) The matrices have order $12$ and integer entries up to a common factor. Integer certificates, sums of squares, for the seven inequalities are checked by the kernel of Lean, in the theorem \texttt{outer\_ge}. The reason is visible in the eigenvectors. On the four blocks parallel to an axis take the values at the wings on the positive side of this axis; $z_a$ permutes these values cyclically. For a function in the sector $(0,0,0)$ they are equal, while for the eigenvectors with eigenvalue $\frac12$ their sum is $0$.
\end{proof}

Let $W$ be a representation of $H_0$. Let $Q_0$ and $Q_2$ be the projections onto the isotypic components of the trivial representation and of the sign, and $Q=Q_0+Q_2$. Let $P'$ be the projection onto the following subspace: in the isotypic component of $(11|1)$ the sum of the sectors different from $(0,0,0)$, and in that of $(1^{11}|1)=(11|1)\otimes\sgn$ the sum of the sectors different from $(2,2,2)$. Put
\begin{equation}\label{eq:X}
  X(W)=c(1-Q)-\delta P' .
\end{equation}
So $X$ is $0$ on the invisible vectors, $\frac12$ on the part of $(11|1)$ and $(1^{11}|1)$ where the eigenvalue $\frac12$ can occur, and $c$ on everything else.

\begin{lemma}\label{lem:X}
$L^\chi(W)\ge X(W)$ for all $\chi\in\Z_4^6$. In particular $L^\chi(W)\ge\frac12$ if $W$ has no one-dimensional constituent.
\end{lemma}
\begin{proof}
We may assume that $W$ is irreducible. If $\dim W=1$, $X=0$. If $W$ is $(11|1)$ and $\chi$ is exceptional, $L^\chi\ge\frac12+\frac12P_0=1-\frac12P'\ge c-\delta P'$, because $c\le1$ and $c-\delta=\frac12$. The case $(1^{11}|1)$ follows by tensoring with the sign. Otherwise $L^\chi\ge c$ by (T1).
\end{proof}

The point is that $X(W)$ does not depend on $\chi$.

For $s\in\Z_4^6$ let
\[
  N_s=\sum_a\bigl(1-E(i^{-s_a}C_a)\bigr).
\]
On a joint eigenvector of the $C_a$ with the eigenvalues $i^{\chi_a}$ it is the number of \emph{mismatches} between $\chi$ and $s$, that is, of sides $a$ with $\chi_a\ne s_a$. For a unit vector $v$ the numbers $\|P_\chi v\|^2$ are a probability distribution on $\Z_4^6$, and we shall speak of the probability and the distribution of mismatches in this sense. We use this on two kinds of spaces $W$. Either $W=\nu$ is an irreducible representation of $S_{24}$, or $W=\varepsilon\otimes\nu$ with $\varepsilon$ a representation of $H$, $H_0$ acts diagonally and $C_a$ acts on $\nu$ only. In both cases $N_s$ commutes with the operators by which $z_x,z_y,z_z$ act on $W$. In the second case these are the diagonal operators $z_a|_\varepsilon\otimes z_a|_\nu$; they commute with $N_s$ because $z_a$ acts on $\nu$ by $C_aC_{\bar a}^{-1}$, and with $Q$ and $P'$ because $z_a\in H_0$.

\begin{lemma}\label{lem:crit}
Let $W$ be a space of one of these two kinds. Then $X(W)+N_s\ge\frac12$ if and only if
\[
  K_i:=c\,\bigl\|Q_i(N_s+\delta)^{-1}Q_i\bigr\|\le1\qquad\text{for }i=0,2.
\]
\end{lemma}
\begin{proof}
$N_s$, $Q_0$, $Q_2$ and $P'$ commute with the $z_a$, so the inequality can be checked in each sector. $Q_0$ lives in the sector $(0,0,0)$ and $Q_2$ in $(2,2,2)$. By Lemma~\ref{lem:low}(1), $P'$ lives in the sectors $(k,0,0)$, $(k+2,2,2)$ with $k\ne0$ and their permutations. These are different from $(0,0,0)$ and from $(2,2,2)$. So in the sector $(0,0,0)$ the claim is $\delta+N_s\ge cQ_0$, and in $(2,2,2)$ it is $\delta+N_s\ge cQ_2$. For a positive operator $A$ and a projection $Q_i$ we have $A\ge cQ_i$ if and only if $c\|Q_iA^{-1}Q_i\|\le1$ \cite[Lemma~4.3]{Pod27c}. So these two claims are equivalent to $K_0\le1$ and $K_2\le1$. In all other sectors the claim is $\delta+N_s-\delta P'\ge0$, which holds because $P'\le1$ and $N_s\ge0$.
\end{proof}

Figure~\ref{fig:sectors} shows this proof as a table.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1mm,y=1mm]
\footnotesize
\fill[black!13] (27,0) rectangle (51,-39) (78,0) rectangle (102,-39);
\foreach \x in {0,27,51,78,102,129,150} {\draw (\x,0)--(\x,-39);}
\foreach \y in {0,-10,-20,-29,-39} {\draw (0,\y)--(150,\y);}
\node[align=left,anchor=west] at (0,-5) {factors of the\\joint turns}; \node[align=left,anchor=west] at (0,-15) {contains}; \node[align=left,anchor=west] at (0,-24.5) {lower bound $X$}; \node[align=left,anchor=west] at (0,-34) {left to prove};
\node at (39,-5) {$(1,1,1)$}; \node at (64.5,-5) {$(w,1,1)$}; \node at (90,-5) {$(-1,-1,-1)$}; \node at (115.5,-5) {$(-w,-1,-1)$}; \node at (139.5,-5) {all others};
\node[align=center] at (39,-15) {invisible\\vectors $\Omega$}; \node[align=center] at (64.5,-15) {record\\holders}; \node[align=center] at (90,-15) {invisible\\vectors $\Omega^-$}; \node[align=center] at (115.5,-15) {record holders\\times the sign}; \node[align=center] at (139.5,-15) {neither};
\node[align=center] at (39,-24.5) {$0$ on $\Omega$,\\$c$ elsewhere}; \node[align=center] at (64.5,-24.5) {$\ge\frac12$}; \node[align=center] at (90,-24.5) {$0$ on $\Omega^-$,\\$c$ elsewhere}; \node[align=center] at (115.5,-24.5) {$\ge\frac12$}; \node at (139.5,-24.5) {$c$};
\node[align=center] at (39,-34) {$\delta+N_s\ge cQ_0$\\($K_0\le1$)}; \node at (64.5,-34) {nothing}; \node[align=center] at (90,-34) {$\delta+N_s\ge cQ_2$\\($K_2\le1$)}; \node at (115.5,-34) {nothing}; \node at (139.5,-34) {nothing};
\end{tikzpicture}
\caption{The sectors. Each column contains the vectors on which the three joint turns act by the given factors; $w$ runs over $i,-1,-i$ and may stand in any of the three places. Both $X$ and $N_s$ preserve every column, so $X+N_s\ge\frac12$ can be checked column by column. Only the two grey columns need work. There the invisible vectors occur, but no record holders, so the margin $\delta=c-\frac12$ is available.}\label{fig:sectors}
\end{figure}

\section{The cases}\label{sec:cases}

Let $V$ be as in \eqref{eq:V}. We state four propositions, which are proved in the following sections, and deduce Theorem~\ref{thm:odd} from them.

\begin{proposition}[nontrivial corners; floating point with error bounds]\label{prop:corner}
Let $\dim\kappa>1$ and let $\rho$ be a representation of $H$; it will be $\varepsilon\otimes\lambda$, restricted to $H$. Then $L^\psi(\kappa\otimes\rho)\ge\frac12$ for all $\psi\in\Z_4^6$.
\end{proposition}

\begin{proposition}[lines; exact, except the shape $(22,2)$]\label{prop:line}
Let $\nu$ be a partition of $24$ with $\dim\nu>1$ that contains a line $\Omega$ or $\Omega^-$. Then there is an operator $X'(\nu)\ge0$ on $\nu$ such that $L^\psi(\nu)\ge X'(\nu)$ for all $\psi$ and $X'(\nu)+N_s\ge\frac12$ for all $s$.
\end{proposition}

\begin{proposition}[edges and wings; exact, final sums in floating point]\label{prop:pair}
Let $\dim\varepsilon>1$ and $\dim\lambda>1$, and let $\lambda$ be different from $(23,1)$ and $(2,1^{22})$. Then $X(\varepsilon\otimes\lambda)+N_s\ge\frac12$ for all $s$.
\end{proposition}

\begin{proposition}[only centres; exact for $\Omega$, by hand for $\Omega^-$]\label{prop:centre}
Let $\kappa,\varepsilon,\lambda,\mu$ be one-dimensional and $\dim\eta>1$. Then $L\ge\frac12$ on $V$.
\end{proposition}

Figure~\ref{fig:tree} shows how the cases fit together. The sectors of Section~\ref{sec:low} are used in cases (3), (5) and (6), through Lemma~\ref{lem:crit}. Cases (2) and (4) need only the last sentence of Lemma~\ref{lem:X}, and cases (1) and (7) do not use the sectors.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1mm,y=1mm,q/.style={draw,rounded corners=1mm,align=center,inner sep=1.2mm},leaf/.style={draw,align=left,anchor=west,inner sep=1.2mm,text width=44mm,minimum height=6.2mm},g/.style={leaf,fill=black!13}]
\footnotesize
\node[q] (k) at (0,0) {$\dim\kappa$}; \node[q] (m) at (0,-14) {$\dim\mu$}; \node[q] (e) at (0,-37) {$\dim\varepsilon$, $\dim\lambda$};
\draw[->] (k)--node[left]{$=1$}(m); \draw[->] (m)--node[left]{$=1$}(e);
\node[leaf] (l1) at (58,0) {(1) Prop.~\ref{prop:corner}, Section~\ref{sec:corners}};
\node[leaf] (l2) at (58,-10) {(2) Lemma~\ref{lem:X}}; \node[g] (l3) at (58,-18) {(3) Prop.~\ref{prop:line}, Section~\ref{sec:one}};
\node[leaf] (l4) at (58,-28) {(4) Lemma~\ref{lem:X}}; \node[g] (l5) at (58,-36) {(5) Prop.~\ref{prop:line}, Section~\ref{sec:one}};
\node[g] (l6) at (58,-44) {(6) Prop.~\ref{prop:pair}, Section~\ref{sec:pair}}; \node[leaf] (l6b) at (58,-52) {(6) gluing, (G3)}; \node[leaf] (l7) at (58,-62) {(7) Prop.~\ref{prop:centre}, Section~\ref{sec:centres}};
\draw (k)--node[above,pos=0.5]{$>1$}(l1.west);
\draw (m.east)--(14,-14)|-(l2.west) node[above,pos=0.75]{$>1$, $\mu$ has no line}; \draw (14,-14)|-(l3.west) node[above,pos=0.75]{$>1$, $\mu$ has a line};
\draw (e.east)--(14,-37)|-(l4.west) node[above,pos=0.75]{one $=1$; $\lambda$ has no line}; \draw (14,-37)|-(l5.west) node[above,pos=0.75]{$1$, $>1$; $\lambda$ has a line};
\draw (14,-37)|-(l6.west) node[above,pos=0.75]{both $>1$, other $\lambda$}; \draw (14,-37)|-(l6b.west) node[above,pos=0.75]{$\lambda=(23,1)$, $(2,1^{22})$}; \draw (14,-37)|-(l7.west) node[above,pos=0.75]{both $=1$};
\foreach \y/\t in {0/{floating point},-10/{by hand},-18/{exact; $(22,2)$ floating point},-28/{by hand},-36/{as (3)},-44/{exact; sums floating point},-52/{by hand},-62/{exact; $\Omega^-$ by hand}} {\node[anchor=west] at (105.5,\y) {\t};}
\end{tikzpicture}
\caption{The cases in the proof of Theorem~\ref{thm:odd}. The letters $\kappa,\varepsilon,\lambda,\mu,\eta$ stand for the corners, the middle edges, the wings, the centres $(2,2)$ and the centres $(2,0)$. We always have $\dim\eta>1$; ``$=1$'' and ``$>1$'' refer to the dimensions of the other factors. Case (6) has two branches. The grey cases use the sectors. The last column says how the inequality of the case is proved; (T1), (M3) and the reduction to $n=5$ are used in addition.}\label{fig:tree}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:odd}]
By Proposition~\ref{prop:reduce} and (M3) it is enough to show $L\ge\frac12$ on all $V$ in \eqref{eq:V}.

\emph{(1) $\dim\kappa>1$.} By \eqref{eq:sum} and Proposition~\ref{prop:corner}, $L\ge\Lout\ge\frac12$.

From now on $\dim\kappa=1$. Then the faces act on $\kappa$ by a common sign, which only shifts $\psi$ by $\zero$ or $\two$.

\emph{(2) $\dim\mu>1$, and $\mu$ contains no line.} By Lemma~\ref{lem:X}, $L\ge\Lin\ge\frac12$.

\emph{(3) $\dim\mu>1$, and $\mu$ contains a line.} We use Proposition~\ref{prop:line} with the roles of outer and inner slices exchanged, in four steps.
\begin{itemize}
\item By \eqref{eq:sum}, $\Lin\ge X'(\mu)\otimes1$. So it is enough to bound $\Lout+X'(\mu)\otimes1$ from below.
\item Both operators commute with the projections onto the isotypic components of $\varepsilon\otimes\lambda$ under $H_0$. So we can treat these components one by one.
\item On the isotypic component of a representation of dimension larger than one we have $\Lout\ge\frac12$ by Lemma~\ref{lem:X}, and $X'(\mu)\ge0$.
\item On the isotypic component of a one-dimensional representation of $H_0$ the outer slices act by scalars on $\kappa\otimes\varepsilon\otimes\lambda$, and on $\mu\otimes\eta$ by products of two commuting families. We diagonalize the outer slices on $\eta$. On each joint eigenspace $\Lout$ is the operator $N_s$ on $\mu$ for some $s$, and $X'(\mu)+N_s\ge\frac12$ by Proposition~\ref{prop:line}.
\end{itemize}
Here it is important that $\Lin$ was replaced by an operator that does not act on $\eta$; the inner and outer slices do not commute on $\eta$.

From now on $\dim\mu=1$. Then the inner slices act on $\mu$ by $1$, since they are even permutations of the centres $(2,2)$, and on the joint eigenspaces of the inner slices on $\eta$ the operator $\Lin$ is $N_s$ on $\lambda$ for some $s$.

\emph{(4) $\varepsilon\otimes\lambda$ has no one-dimensional constituent under $H_0$.} Then $L\ge\Lout\ge\frac12$ by Lemma~\ref{lem:X}. This covers the case that exactly one of $\varepsilon,\lambda$ is one-dimensional, unless $\lambda$ contains a line.

\emph{(5) $\dim\varepsilon=1$, and $\lambda$ with $\dim\lambda>1$ contains a line.} By \eqref{eq:sum}, $\Lout\ge X'(\lambda)\otimes1$, up to the sign of $\varepsilon$, which only shifts $\psi$. So $L\ge X'(\lambda)+N_s\ge\frac12$ by Proposition~\ref{prop:line}.

\emph{(6) $\dim\varepsilon>1$ and $\dim\lambda>1$.} If $\lambda\notin\{(23,1),(2,1^{22})\}$, then $L\ge X(\varepsilon\otimes\lambda)+N_s\ge\frac12$ by Proposition~\ref{prop:pair}.

It remains $\lambda=(23,1)$; the transposed shape differs by a sign. Here we use gluing and no computation. In the gluing of (G3) the wings become the $24$ corner stickers \cite[Section~8]{Pod27c}. The functions on these stickers decompose under $\Z_3\wr S_8$ into representations of the dimensions $1,7,8,8$, so $(23,1)$ has no one-dimensional constituent. As $\kappa$ and $\mu$ are one-dimensional, $V$ has no $G_3$-invariant vector: $G_3$ contains the group $\Z_3^7\rtimes A_8$ of even permutations of the corners with total twist $0$, and an irreducible representation of $\Z_3\wr S_8$ that has an invariant vector for this subgroup is one-dimensional \cite[proof of Lemma~2.4]{Pod27c}. So $L\ge\frac12$ by (G3).

\emph{(7) $\varepsilon$ and $\lambda$ are one-dimensional.} This is Proposition~\ref{prop:centre}.
\end{proof}

\section{Proof of Proposition~\ref*{prop:line}: one orbit with a line}\label{sec:one}

We have to find $X'(\nu)$. For all shapes except $(22,2)$ and its transpose we take $X'=X$ and verify $K_i\le1$ (Lemma~\ref{lem:crit}). For a unit vector $\Omega$ and the joint spectral projections $P_\chi$ of the $C_a$ on $\nu$ put $p_\chi=\|P_\chi\Omega\|^2$. If $Q_i$ has rank one,
\[
  K_i=c\sum_\chi\frac{p_\chi}{N(\chi-s)+\delta},
\]
with $N(\chi)$ from Section~\ref{sec:setup}. If $Q_i$ has rank two, the norm is at most the trace, so $K_i$ is at most the sum of the two numbers for an orthonormal basis.

\emph{Shapes with $\Omega$ (exact).} The function $g\mapsto\langle\Omega|g|\Omega\rangle$ on $S_{24}$ is the zonal spherical function of the Gelfand pair $(S_{24},H)$ for the shape $\nu$. The $C_a$ generate a group isomorphic to $\Z_4^6$, and $4^6p_\chi$ is the Fourier transform of the restriction of the spherical function to this group. A program computes the spherical functions of all $77$ shapes with even rows from the eigenvalue equations of the class sums, in exact rational arithmetic; the equations are checked afterwards. The transposed shapes differ by a shift of $\chi$ by $\two$. The largest $K$ over all $s$ is at most $0.81667$, for $(20,4)$, except for the shape $(22,2)$. For the $11$ shapes with a plane we choose the vectors on which $H$ acts trivially and by the total flip. The second one is the vector $\Omega$ of the transposed shape times a sign. The sum of the two numbers is at most $0.76983$. So Lemma~\ref{lem:crit} applies with $X'=X$. Here $X\ge\frac12(1-Q)\ge0$, because $P'\le1-Q$ and $c-\delta=\frac12$.

\emph{The shape $(22,2)$ (floating point).} Here $K_0>1$ for some $s$, and $X$ is not sufficient. Under $H$ the shape decomposes into $(12|-)$, $(11,1|-)$, $(10,2|-)$, $(10|2)$ and $(10,1|1)$, of the dimensions $1$, $11$, $54$, $66$ and $120$. Let $X'$ be the sum of the isotypic projections of the last four with the coefficients $0.63$, $0.90$, $0.68$ and $0.90$. We use explicit matrices of order $276$, on the pairs of wings. For all $4096$ characters $\psi$ the operator $L^\psi$ is at least the given coefficient on each component, and for all $4096$ characters $s$ we have $X'+N_s\ge0.518$; up to symmetries these are $2080$ matrices each. The inequalities are proved by Cholesky factorizations; the rounding errors are below $2\cdot10^{-7}$ (Appendix~\ref{app:round}), and the margin is $0.018$.

\emph{Shapes with $\Omega^-$ (by hand).} Again $X'=X$. By \cite[Lemma~4.2(4)]{Pod27c}, $p_\chi=\frac1{64}$ if $\chi_{\bar a}=\chi_a+2$ for all $a$, and $p_\chi=0$ otherwise. So the three axes are independent. If $s_{\bar a}=s_a+2$ on an axis, the number of mismatches on it is $0$ with probability $\frac14$ and $2$ with probability $\frac34$; otherwise it is $1$ or $2$ with probability $\frac12$ each. The largest value over the eight kinds of $s$ is the one for three axes of the first kind,
\[
  c\Bigl(\frac{1/64}{\delta}+\frac{9/64}{2+\delta}+\frac{27/64}{4+\delta}+\frac{27/64}{6+\delta}\Bigr)<0.22742 .
\]
This proves Proposition~\ref{prop:line}.\qed

\section{Proof of Proposition~\ref*{prop:pair}: edges and wings}\label{sec:pair}

We have to show $K_0\le1$ and $K_2\le1$ for $W=\varepsilon\otimes\lambda$. Table~\ref{tab:pair} shows the plan: one general estimate covers all $\varepsilon$ but three, and these three need more information about $\lambda$.

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{llll}
\toprule
$\varepsilon$ & $\lambda$ & method & largest $K$\\
\midrule
all except the following & all & local types, Lemma~\ref{lem:types} & $0.82923$\\
$(11|1)$, $(11,1|-)$ & all except $29$ pairs $(\varepsilon,\lambda)$ & one marked block, $K_\gamma$ & $0.95173$\\
$(11|1)$, $(11,1|-)$ & the remaining $29$ pairs & linear programs & $0.9629$\\
$(10|2)$ & contains only one of $(10|2)$, $(2|10)$ & local types with $H_4$ & $0.9159$\\
$(10|2)$ & contains both & sectors and content sums & $0.99444$\\
\bottomrule
\end{tabular}
\medskip
\caption{The estimates of Section~\ref{sec:pair}. All numbers must be at most $1$.}\label{tab:pair}
\end{table}

Since $(\varepsilon\otimes\sgn)\otimes\lambda$ has the trivial representation of $H_0$ where $\varepsilon\otimes\lambda$ has the sign, it is enough to bound $K_0$ for all $\varepsilon$ with $\dim\varepsilon>1$. The vectors in the range of $Q_0$ correspond to the $H_0$-intertwiners $\varphi:\varepsilon\to\lambda$, where we use that $\varepsilon$ is self-dual. So $K_0$ is the supremum over $\varphi\ne0$ of
\begin{equation}\label{eq:Kphi}
  c\,\frac{\tr\bigl(\varphi^*(N_s+\delta)^{-1}\varphi\bigr)}{\tr(\varphi^*\varphi)} .
\end{equation}
We denote the supremum over $s$ and $\varphi$ by $K(\varepsilon,\lambda)$.

\subsection{Local types}
For each axis the slices $C_a,C_{\bar a}$ move only the $8$ wings of the four blocks parallel to the axis. So $N_s$ is a sum of three commuting operators, one for each axis, which act through the three factors of $S_8^3\subset S_{24}$. Let $H_4=\Z_2\wr S_4$ be the group of four blocks and $H_4^+$ its subgroup of total flip $0$; then $H_4^3\subset H$ and $(H_4^+)^3\subset H_0$.

The function $1/(m+\delta)$ of the number of mismatches $m$ does not factor over the three axes, but $x^m$ does. We therefore bound $1/(m+\delta)$ by a positive combination of seven exponentials: there are rational numbers $w_k\ge0$ and $x_k\in[0,1]$, $k=1,\dots,7$, computed in the file \texttt{tables.py}, such that
\begin{equation}\label{eq:major}
  \frac1{m+\delta}\le\sum_kw_kx_k^m\qquad(m=0,1,\dots,6).
\end{equation}
This is checked in exact arithmetic.
For an irreducible representation $E$ of $H_4$, a partition $\nu$ of $8$ and $t\in\Z_4^2$ let $u(E,\nu,t,x)$ be the largest value of $\tr(\phi^*x^{N_t}\phi)$ over all $H_4^+$-intertwiners $\phi:E\to\nu$ with $\tr\phi^*\phi=1$, where $N_t$ is the operator $N_s$ for the two slices of one axis.

\begin{lemma}\label{lem:types}
Let $w_\varepsilon(E_1,E_2,E_3)$ be the fraction of the dimension of $\varepsilon$ that belongs to the type $E_1\otimes E_2\otimes E_3$ of $H_4^3$. Then
\[
  K(\varepsilon,\lambda)\le c\,\max_{t_1,t_2,t_3}\sum_{E_1,E_2,E_3}w_\varepsilon(E_1,E_2,E_3)\sum_kw_k\prod_{i=1}^3\max_\nu u(E_i,\nu,t_i,x_k).
\]
\end{lemma}
\begin{proof}
By \eqref{eq:major}, $(N_s+\delta)^{-1}\le\sum_kw_kx_k^{N_s}$, and $x_k^{N_s}$ is a product of three commuting operators, one for each axis. The trace in \eqref{eq:Kphi} is the sum over the isotypic components of $\varepsilon$ under $H_4^3$; let $\Pi_E$ be the projection onto the component of type $E=(E_1,E_2,E_3)$. Since $x_k^{N_s}$ commutes with the projections of $\lambda$ onto the types $\nu_1\otimes\nu_2\otimes\nu_3$ of $S_8^3$, the types $\nu$ contribute separately. The space of $(H_4^+)^3$-intertwiners from $E_1\otimes E_2\otimes E_3$ to $\nu_1\otimes\nu_2\otimes\nu_3$ is the tensor product of the local spaces, and the quadratic form of $x_k^{N_s}$ on it is the tensor product of three positive forms; multiplicity spaces only add identity factors. So its norm is the product of the three norms, also on vectors that are not product vectors, and
\[
  \tr(\Pi_E\varphi^*x_k^{N_s}\varphi\Pi_E)\le\tr(\varphi^*\varphi\Pi_E)\prod_i\max_\nu u(E_i,\nu,t_i,x_k).
\]
It remains to show $\tr(\varphi^*\varphi\Pi_E)=w_\varepsilon(E)\tr(\varphi^*\varphi)$. If $\varepsilon=(\alpha|\beta)$ with $\alpha\ne\beta$, then $\varphi^*\varphi$ is a scalar. If $\alpha=\beta$, it is a scalar on each of the two inequivalent halves of $\varepsilon$. The flip of a single block lies in $H_4^3$, exchanges the two halves, and commutes with $\Pi_E$. So $\Pi_E$ takes up the same fraction of both halves.
\end{proof}

The numbers $u(E,\nu,t,x)$ are the largest eigenvalues, relative to the form $\tr\phi^*\phi$, of matrices of order at most $4$ whose entries are polynomials in $x$ with coefficients in $\mathbb Q(i)$. For the $20$ types $E$ and $22$ partitions $\nu$ a program computes these matrices exactly from Young's seminormal form, and proves rational upper bounds for the largest eigenvalues by exact factorizations. With these numbers, and with the sums over $E$ and $k$ evaluated in floating point (all terms are nonnegative, see Appendix~\ref{app:round}), Lemma~\ref{lem:types} gives
\begin{equation}\label{eq:general}
  K(\varepsilon,\lambda)\le0.82923\quad\text{for all }\lambda\text{ and all }\varepsilon\notin\{(12|-),(11|1),(11,1|-),(10|2)\}.
\end{equation}
For the remaining three $\varepsilon$ the bound depends on $\lambda$.

\subsection{One marked block: \texorpdfstring{$(11|1)$ and $(11,1|-)$}{(11|1) and (11,1|-)}}\label{sec:marked}
For a block $e$ let $d_e\in\varepsilon$ be the following vector: for $\varepsilon=(11,1|-)$ the indicator function of $e$ minus its mean, for $\varepsilon=(11|1)$ the odd function supported on $e$. We call $e$ the \emph{marked block}. The twelve vectors $d_e$ have equal norms, and the traces in \eqref{eq:Kphi} are proportional to the sums of the diagonal elements over the $d_e$. An $H_0$-intertwiner $\varphi$ is the sum of an $H$-intertwiner from $(\alpha|\beta)$ and one from $(\beta|\alpha)$.

First let $\varphi$ be of the first kind. The vector $\varphi d_e$ is invariant under the group $H_{11}$ of the other $11$ blocks. So it lies in the sum of the spaces $\Omega_\gamma\otimes U_\gamma$, where $\gamma$ runs over the partitions of $22$ with even rows that are contained in $\lambda$, $\Omega_\gamma$ is the invariant vector in the representation $\gamma$ of the group $S_{22}$ of the other $22$ wings, and $U_\gamma$ is a representation of the group $S_2$ of the two wings of $e$. We drop the axis of $e$ from $N_s$. The slices of the other two axes move only wings of the other blocks, so \eqref{eq:Kphi} is at most $\max_\gamma K_\gamma$, where
\[
  K_\gamma=c\,\max_s\bigl\langle\Omega_\gamma\big|(N_s'+\delta)^{-1}\big|\Omega_\gamma\bigr\rangle
\]
and $N_s'$ is the sum over two axes, acting on $\gamma$. For the second kind the same holds after $\lambda$ is transposed and $s$ shifted by $\two$. After the axis of $e$ has been dropped there are no cross terms between the two kinds, because the flip of $e$ commutes with $N_s'$ and distinguishes them. In exact arithmetic
\[
  K_\gamma\le0.95173\qquad\text{for all }\gamma\ne(22),(20,2),(18,4),(18,2,2).
\]

It remains to treat the $\lambda$ that arise from one of these four $\gamma$ by adding two boxes, or their transposes. Apart from $(23,1)$ these are $29$ pairs $(\varepsilon,\lambda)$, and for them only the first kind occurs. We bound \eqref{eq:Kphi} by a linear program: we do not know how the vectors $\varphi d_e$ are distributed over the types of the three axes, but we know some linear conditions, and we take the worst distribution that satisfies them. Here $\varphi^*\varphi$ is a scalar, and we may assume that $\|\varphi d_e\|=1$. Write $d_e=\sum_Ed_e^E$ according to the types $E$ of $H_4$ on the axis of $e$. Let $\pi(E,\nu,\sigma_1,\sigma_2)$ be the squared norm of the component of $\varphi d_e^E$ that has the types $\nu,\sigma_1,\sigma_2$ for $S_8$ on the axis of $e$ and on the two other axes, averaged over the four blocks $e$ of one axis; $\sigma_1,\sigma_2$ have even rows. Let $q_\gamma$ be the masses of the components $\gamma$. These numbers are nonnegative and satisfy the following linear equations.
\begin{itemize}
\item $\sum_{\nu,\sigma_1,\sigma_2}\pi(E,\nu,\sigma_1,\sigma_2)$ is the fraction of $\|d_e\|^2$ in the type $E$: it is $\frac2{11},\frac9{11}$ for $E=(4|-),(3,1|-)$ if $\varepsilon=(11,1|-)$, and $1$ for $E=(3|1)$ if $\varepsilon=(11|1)$.
\item $\sum_{E,\nu}\pi(E,\nu,\sigma_1,\sigma_2)=\sum_\gamma q_\gamma P_\gamma(\sigma_1,\sigma_2)$ and $\sum_\gamma q_\gamma=1$. Here $P_\gamma(\sigma_1,\sigma_2)$ is the mass of $\Omega_\gamma$ on the types $\sigma_1,\sigma_2$ of two axes, which is computed exactly from the spherical functions.
\item The sum of all transpositions acts on $\lambda$ by the content sum $\ct\lambda$. The sum of the $12$ transpositions inside the blocks has the trace $(|\alpha|-|\beta|)\dim\varepsilon$ on $\varepsilon$, and the other $264$ are conjugate under $H$. So each of them has the mean value $\tau=(\ct\lambda-|\alpha|+|\beta|)/264$. Each axis contains $24$ of them. If $T$ denotes the content sum of the type on an axis minus the contribution of the flips, then the mean of $T$ on the axis of $e$ plus twice its mean on another axis is $72\tau$; the two other axes have the same mean, because $H$ contains the permutations of the blocks.
\end{itemize}
The objective is as follows. Since $\varphi d_e$ is fixed by the groups $H_4$ of the two other axes, its component of type $(\nu,\sigma_1,\sigma_2)$ lies in $\nu\otimes\Omega_{\sigma_1}\otimes\Omega_{\sigma_2}$. Let $\rho_i(k)$ be the probability of $k$ mismatches with $s$ for the vector $\Omega_{\sigma_i}$, $k=0,1,2$, and let $\Pi_j$ be the projection in $\nu$ onto the vectors with $j$ mismatches on the axis of $e$. Then \eqref{eq:Kphi} is at most
\[
  \sum\pi(E,\nu,\sigma_1,\sigma_2)\,f_s(E,\nu,\sigma_1,\sigma_2),
\]
where $f_s$ is the largest eigenvalue of the quadratic form
\[
  \phi\mapsto\sum_{j,k,l=0}^2\frac c{j+k+l+\delta}\,\rho_1(k)\,\rho_2(l)\,\tr(\phi^*\Pi_j\phi)
\]
on the $H_4$-intertwiners $\phi:E\to\nu$, relative to the form $\tr\phi^*\phi$; the matrices have order at most $2$. There are no cross terms between different types $E\ne E'$: averaged over the four blocks $e$ of the axis they contain the operator $\sum_e|d_e^{E'}\rangle\langle d_e^E|$, which is an intertwiner from $E$ to $E'$ and therefore $0$. Up to symmetries there are $7$ classes of pairs $(s_a,s_{\bar a})$ for one axis, and the two axes without $e$ can be exchanged, so there are $7\cdot28=196$ classes of $s$. For each pair $(\varepsilon,\lambda)$ and each class the value of a dual vector gives an upper bound (Appendix~\ref{app:round}). The largest one is $0.9629$, for $(11,1|-)$ and $\lambda=(21,3)$.

\subsection{Two marked blocks: \texorpdfstring{$(10|2)$}{(10|2)}}
If $\lambda$ contains only one of the representations $(10|2)$ and $(2|10)$ of $H$, every $\varphi$ is an $H$-intertwiner from $(10|2)$ or from $(2|10)$. Then Lemma~\ref{lem:types} holds with $H_4$ in place of $H_4^+$ in the definition of $u$, and the program for \eqref{eq:general} gives $K(\varepsilon,\lambda)\le0.9159$. Now let $\lambda$ contain both. We bound the trace in \eqref{eq:Kphi} sector by sector. The idea is that $N_s$ is at least the number of nonzero entries of the sector, and that in the sector $(0,0,0)$ it vanishes with probability at most $\frac89$.

The space $(10|2)$ has an orthonormal basis $d_{ef}$ indexed by the $66$ unordered pairs of blocks; a flip of $e$ or $f$ changes the sign of $d_{ef}$. We may assume that $\varphi$ is an isometry. The $z_a$ act by permutations of the basis if the signs are chosen along the cycles. For each axis the pairs inside it form an orbit of length $4$ and one of length $2$, and the $16$ pairs with one block on each of two given axes form one orbit of $\Z_4^2$. So each sector different from $(0,0,0)$ has dimension at most $4$, and the sectors with $0$, $1$ and $2$ nonzero entries have the total dimensions $9$, $30$ and $27$. The intertwiner $\varphi$ preserves sectors. On the sector $(k_x,k_y,k_z)$ of $\lambda$ the characters $\chi$ of the $C_a$ satisfy $\chi_a-\chi_{\bar a}=k_a$ for one side $a$ of each axis.

\emph{If $s_a\ne s_{\bar a}$ for some $a$,} $N_s$ can vanish only on one sector, which is not $(0,0,0)$. So
\[
  K\le\frac c{66}\Bigl(\frac4\delta+\frac{62}{1+\delta}\Bigr)<0.830 .
\]

\emph{If $s_a=s_{\bar a}$ for all $a$,} then $N_s$ is at least the number of nonzero entries of the sector, and on the sector $(0,0,0)$ it is even, because there $\chi_a=\chi_{\bar a}$. We show that $N_s=0$ has probability at most $\frac89$ for each of the nine normalized orbit sums $v$ in the sector $(0,0,0)$. Then
\begin{equation}\label{eq:tentwo}
  K\le\frac c{66}\Bigl(\frac8\delta+\frac{30}{1+\delta}+\frac{28}{2+\delta}\Bigr)<0.99444 .
\end{equation}
Choose an axis that contains none of the marked blocks of $v$. The image $\varphi v$ is fixed by the group $H_4^+$ of this axis, and $N_s=0$ requires a prescribed character of one $4$-cycle on it.
\begin{itemize}
\item \emph{The types $(8)$ and $(1^8)$ have together mass at most $\frac23$.} Consider first the part of $\varphi$ that is an $H$-intertwiner from $(10|2)$. Then $\varphi d_{ef}$ is invariant under the group $H_{10}$ of the other ten blocks, and only shapes with even rows occur on the axis, so $(1^8)$ does not. Since $\lambda$ contains both $(10|2)$ and $(2|10)$, it contains a partition of $20$ with even rows and one with even columns, and each of them lacks only four boxes of $\lambda$. The second one has first row at most $10$, so the first row of $\lambda$ is at most $14$, and the same holds for $\lambda'$. So $\varphi d_{ef}$ lies in the sum of the $\Omega_\gamma$ with $|\gamma|=20$, even rows, and $\gamma_1\le14$. By dominance $\ct\gamma\le\ct(14,6)=100$. The $10$ transpositions inside the blocks act by $1$ and the other $180$ have equal mean values, so the mean content sum on the axis is at most $4+24\cdot\frac{100-10}{180}=16$. The content sum is $28$ for $(8)$ and at least $-8$ for the other shapes with even rows, so the mass of $(8)$ is at most $\frac{16+8}{28+8}=\frac23$. For the other part of $\varphi$ we transpose $\lambda$, and $(8)$ and $(1^8)$ are exchanged. There are no cross terms between the two parts, nor between different $d_{ef}$ in the orbit sum: they are distinguished by the flip of a block outside the chosen axis, either one of the marked blocks or one of the at least four others, and this flip commutes with the group $S_8$ of the chosen axis.
\item \emph{On all other types a given character of a given $4$-cycle has probability at most $\frac23$.} This is a statement about the vectors fixed by $H_4^+$ in the representations $(6,2)$, $(4,4)$, $(4,2,2)$ of $S_8$ and their transposes; the matrices have order at most $2$, and an exact computation gives the largest eigenvalue $(3+\sqrt5)/8=0.6545\ldots$
\end{itemize}
So the probability of $N_s=0$ is at most $\frac23+\frac13\cdot\frac23=\frac89$. This proves \eqref{eq:tentwo} and Proposition~\ref{prop:pair}.\qed

\section{Proof of Proposition~\ref*{prop:centre}: only centres}\label{sec:centres}

Now only the centres $(2,0)$ carry a representation of dimension larger than one, and no other piece helps. The slices act on $\eta$, up to scalars: there are signs $\theta_1,\theta_2$ such that the outer slices act by $\theta_1b_a$ and the inner ones by $\theta_2c_a$. A centre $(2,0)$ is given by $(f,g)$; $b_a$ rotates $g$ about $a$ if $f=a$, and $c_a$ rotates $f$ about $a$ if $g=a$. The products $g_a=b_ac_a$ act on the $24$ centres as the faces of the $3\times3\times3$ cube act on the edge stickers, with the blocks $\{(f,g),(g,f)\}$. So the glued operator
\[
  L^{(1)}=\sum_a\bigl(1-E(\theta_1\theta_2\,g_a)\bigr)
\]
is $L^{\zero}(\eta)$ if $\theta_1\theta_2=1$ and $L^{\two}(\eta)$ if $\theta_1\theta_2=-1$. By (G3), $L\ge\frac12$ unless a one-dimensional constituent of $\eta|_{H_0}$ is annihilated by $L^{(1)}$. There remain two cases.

\subsection{\texorpdfstring{$\eta$ contains $\Omega$ and $\theta_1\theta_2=1$}{Omega}}
As in \cite[Section~6]{Pod27c} we compare two gluings. In the second one the outer slice at $a$ is glued to the inner slice at $\bar a$, turned in the same direction in space: $g'_a=b_ac_{\bar a}^{-1}$. The map $\vartheta:(f,g)\mapsto(f,\bar g)$ commutes with $b_a$ and conjugates $c_a$ into $c_{\bar a}^{-1}$, so it exchanges the two gluings. By (G), $L=L^{(i)}+D_i$ with $D_i\ge0$. Shapes with $\Omega$ do not contain $(11|1)$, so (T1) gives $L^{(i)}\ge c'(1-R_i)$, where $R_1$ is the projection onto the space of the vectors $\Omega$ and $R_2=\vartheta R_1\vartheta$. With $\bar D=\frac12(D_1+D_2)$ we get
\[
  L\ge c'+\bar D-\tfrac{c'}2(R_1+R_2),
\]
and $L\ge\frac12$ follows if the norm of the matrix $\frac{c'}2\langle\Omega_i|(\bar D+\delta')^{-1}|\Omega_j\rangle$, $i,j\in\{1,2\}$, $\Omega_2=\vartheta\Omega_1$, is at most $1$. Since $\vartheta$ commutes with $\bar D$, this means $\frac{c'}2\langle\Omega_1|(\bar D+\delta')^{-1}(1\pm\vartheta)|\Omega_1\rangle\le1$. The left-hand side is an integral of $\frac{c'}2(t+\delta')^{-1}$ for a positive measure on the spectrum of $\bar D$. Its moments $m_k=\langle\Omega_1|\bar D^k(1\pm\vartheta)|\Omega_1\rangle$, $k=0,1,2$, are finite sums of values of the spherical function, and for every measure $\rho$ on $[0,\infty)$ with these moments
\[
  \int\frac{d\rho(t)}{t+\delta'}\le\frac{m_0-w}{\delta'}+\frac w{m_2/m_1+\delta'},\qquad w=\frac{m_1^2}{m_2}.
\]
Indeed, the quadratic polynomial that agrees with $(t+\delta')^{-1}$ at $t=0$ and to second order at $t=m_2/m_1$ is nowhere smaller on $[0,\infty)$, and its integral is the right-hand side. In exact arithmetic the result is at most $0.41392$ for the $76$ shapes with even rows and $\dim\eta>1$ and both choices $\theta_1=\theta_2=\pm1$; this covers the transposed shapes. For the $11$ shapes with a plane there are two vectors $\Omega$, and the matrix has order $4$. It is positive, so its norm is at most the sum of the norms of the two diagonal blocks, one for each of the two vectors; this sum is at most $0.59443$.

\subsection{\texorpdfstring{$\eta$ contains $\Omega^-$ and $\theta_1\theta_2=-1$}{Omega minus}}
This part uses no computer, apart from (T1). Here the eigenvectors with eigenvalue $\frac12$ may occur, since $\eta$ may contain $(1^{11}|1)$. Let $P_-$ be the projection onto the isotypic component of $(1^{11}|1)$ and $Q_-$ the projection onto the line $\Omega^-$. By (T1) and (M3), $L^{(1)}=L^{\two}(\eta)\ge c'(1-Q_--P_-)+\frac12P_-$. So $L=L^{(1)}+D_1\ge\frac12$ follows from $c'Q_-+\delta'P_-\le D_1+\delta'$. Conjugating with $(D_1+\delta')^{-1/2}$ and using the triangle inequality for the norm, we see that this follows from
\begin{equation}\label{eq:minus}
  c'\bigl\|Q_-(D_1+\delta')^{-1}Q_-\bigr\|+\delta'\bigl\|P_-(D_1+\delta')^{-1}P_-\bigr\|\le1 .
\end{equation}
We have $D_1=\sum_aD_a$ with $D_a=(1-E(\theta_1b_a))+(1-E(\theta_2c_a))-(1-E(\theta_1\theta_2g_a))$. Since the inverse is operator convex,
\begin{equation}\label{eq:convex}
  (D_1+\delta')^{-1}\le\frac13\sum_{\text{axes}}\bigl(3(D_a+D_{\bar a})+\delta'\bigr)^{-1}.
\end{equation}
The elements $b_a,c_a$ move the $8$ centres of four blocks, and $b_{\bar a},c_{\bar a}$ those of four others.

Let $v$ be a unit vector on which the group of these four blocks acts by the sign of the permutation of the blocks, possibly times the total flip. Then $\langle v|b_a^jc_a^k|v\rangle=0$ for $j\ne k$. The argument is the one of \cite[Lemma~4.2(4)]{Pod27c}, for eight centres instead of all. Indeed, modulo powers of $g_a$ we may assume that the element is a nontrivial power of $c_a$. The matching of the eight centres and its image form one cycle with four edges of each matching, or two cycles with two edges of each. Let such a cycle have $2r$ edges of each matching. A reflection of it that fixes two edges of the first matching acts on the edges of the first matching with $r-1$ transpositions and on those of the second with $r$. So it acts on $v$ and on its image by opposite signs, and the two vectors are orthogonal. For $j=k$ the value is $(-1)^j$. Therefore the joint spectral measure of $\theta_1b_a$ and $\theta_2c_a$ for $v$ is uniform on the four pairs of eigenvalues with product $1$, and $D_a$ takes the value $0$ with probability $\frac14$ and $2$ with probability $\frac34$.

For $g=b_a^jc_a^kb_{\bar a}^{j'}c_{\bar a}^{k'}$ with $j\ne k$ the same reflection commutes with $b_{\bar a}$ and $c_{\bar a}$, so $\langle v|g|v\rangle=0$, and likewise for $j'\ne k'$; for $j=k$ and $j'=k'$ the value is $(-1)^{j+j'}$ if the group of all eight blocks acts on $v$ in the same way. So for $\Omega^-$ the two sides of an axis are independent, and by \eqref{eq:convex} the first term of \eqref{eq:minus} is at most $c'e_2$. Here and below
\[
  e_1=\frac{1/4}{\delta'}+\frac{3/4}{6+\delta'},\qquad e_2=\frac{1/16}{\delta'}+\frac{6/16}{6+\delta'}+\frac{9/16}{12+\delta'} .
\]
Under $H$ the range of $P_-$ is the sum of the components of $(1^{11}|1)$ and of $(1|1^{11})$. The first one is spanned by copies of vectors $f_e$, one for each block $e$; $f_e$ changes its sign if $e$ is flipped, and the group of the other blocks acts on it by the sign of the permutation of the blocks. In the second one the same holds after multiplication by the total flip. Fix an axis and write a vector of this component as $v=v_a+v_{\bar a}+v_0$, according to whether $e$ is moved by the side $a$, by $\bar a$, or by neither. On $v_0$ both sides behave as before, which gives $e_2$. On $v_a$ we drop $D_a\ge0$ and get $e_1$, and in the same way on $v_{\bar a}$; vectors $f_e$ with different $e$ or from different components give no cross terms, because they have different eigenvalues for the flip of some block that the slices in question do not move, one of the marked blocks or a third one. By the Cauchy--Schwarz inequality
\[
  \bigl\langle v\big|\bigl(3(D_a+D_{\bar a})+\delta'\bigr)^{-1}\big|v\bigr\rangle\le\bigl(\sqrt{e_1}\,\|v_a\|+\sqrt{e_1}\,\|v_{\bar a}\|+\sqrt{e_2}\,\|v_0\|\bigr)^2\le(2e_1+e_2)\|v\|^2 .
\]
So the left-hand side of \eqref{eq:minus} is at most $c'e_2+\delta'(2e_1+e_2)<0.29477+0.63152<0.9263$. This proves Proposition~\ref{prop:centre}.\qed

\section{Proof of Proposition~\ref*{prop:corner}: nontrivial corners}\label{sec:corners}

This section reports a computation; it extends one of \cite{Pod27c} and does not use the sectors. Its logic is complete here: the reduction to three faces at a corner, with the worst distribution of masses (Section~\ref{sec:threefaces}), and the list of certified bounds (Section~\ref{sec:bounds}). The bounds themselves are produced by programs; see Appendix~\ref{app:round}. In this section $v$ is a corner of the cube, and representations of $\Z_3\wr S_m$ are labelled by triples of partitions. Everything takes place on the $3\times3\times3$ cube, with a factor $i^{\psi_a}$ for each face $a$, which comes from the other orbits. We may assume that $\kappa$ and $\rho$ are irreducible. For $\psi=\zero$ the claim follows from (M3), since $\kappa\otimes\rho$ contains no $G_3$-invariant vector, and tensoring $\rho$ with the sign gives $\psi=\two$.

\subsection{Three faces at a corner}\label{sec:threefaces}
Every face contains four corners. So
\[
  L^\psi=\frac14\sum_vL_v,
\]
where $v$ runs over the eight corners and $L_v$ is the sum of the terms of $L^\psi$ for the three faces at $v$. These faces move seven corners and nine edges. So $L_v$ acts through $\Z_3\wr S_7$ and $\Z_2\wr S_9$. For irreducible representations $C$ and $E$ of these groups and the triple $t_v$ of characters of the three faces let $g(C,E,t_v)$ be a lower bound for $L_v$ on $C\otimes E$, and $g_v(C)=\min_Eg(C,E,t_v)$, where $C\subset\kappa$ and $E\subset\rho$. For a unit vector $u$ let $m_v(C)$ be its mass on the component of type $C$ at the corner $v$, and let $\langle L^\psi\rangle=\langle u|L^\psi|u\rangle$. Then
\[
  \langle L^\psi\rangle\ge\frac14\sum_v\sum_Cm_v(C)\,g_v(C).
\]
The masses at a single corner are not known. But the sum over $v$ of the projections onto the type $C$ commutes with $\Z_3\wr S_8$, so it is a scalar on $\kappa$, and
\[
  \sum_vm_v(C)=8\,\frac{\dim C}{\dim\kappa}.
\]
So the lower bound is the minimum over all distributions $m_v(C)\ge0$ with $\sum_Cm_v(C)=1$ and these sums. We divide the types $C\subset\kappa$ into two classes. Let $a_v$ and $b_v$ be the smallest values of $g_v(C)$ in the first and in the second class, and let $M=8\sum\dim C/\dim\kappa$, summed over the first class, be its total mass. Then
\begin{equation}\label{eq:worst}
  \langle L^\psi\rangle\ge\frac14\Bigl(\sum_vb_v+\min\Bigl\{\sum_vm_v(a_v-b_v):0\le m_v\le1,\ \sum_vm_v=M\Bigr\}\Bigr),
\end{equation}
and the minimum puts the mass $M$ on the corners with the smallest differences $a_v-b_v$. In the program the first class consists of the types with $g_v(C)<\frac14$ for some triple of characters. 

\begin{remark}
It would be wrong to take $m_v=M/8$ for all $v$ unless the numbers $a_v-b_v$ are equal. An earlier version of this count contained this mistake. It was distributed with \cite{Pod27c} as an auxiliary program that no proof uses. The remark in version~1.0 of \cite[Section~9]{Pod27c} that $28$ direct matrices are sufficient was based on it and is replaced by the count below.
\end{remark}

\subsection{The bounds}\label{sec:bounds}
The bounds $g$ come from the following computations.
\begin{itemize}
\item $g\ge0.25$ for all $6{,}546$ pairs $(C,E)$, up to permutations of the components of $C$ and of $E$ and up to tensoring both with the sign, and all triples of characters, except for seven combinations with $C=(7|-|-)$.
\item $g\ge0.31$ for $214$ pairs with $C=(6,1|-|-)$ or $(6|1|-)$, with a few exceptions.
\item $g\ge0.28$ for $900$ pairs with $C$ one of $(5,2)$, $(5,1,1)$, $(5,1|1)$, $(5|2)$, $(5|1,1)$, $(5|1|1)$.
\item $g\ge0.34$ for $C=(6,1|-|-)$ or $(6|1|-)$ if at most one of the three characters is not zero.
\item Separate certified bounds for $4{,}960$ small combinations, of dimension at most $441$, obtained from dense matrices. They contain the exceptions.
\end{itemize}
The first four items are established by two programs for large matrices, each with its own error analysis. The proof rests on the program that Astra wrote from a statement of the claim; our program is an independent confirmation. Both use the fact that a large eigenvalue of a sum of three projections forces a large product of two of them; the details are in \cite[Appendix~A]{Pod27c}, and the changes for other thresholds in Appendix~\ref{app:round}.

If all eight corners contribute the bound $0.25$, \eqref{eq:worst} gives exactly $\frac12$. This happens often, so sums that are within $10^{-9}$ of $\frac12$ are evaluated in exact arithmetic. With these bounds \eqref{eq:worst} gives $L^\psi\ge\frac12$ for all $(\kappa,\rho,\psi)$ except for $464$ combinations, up to the symmetries of the cube, cyclic permutations of the three components of $\kappa$ and the exchange of the two components of $\rho$. In all of them five entries of $\psi$ are equal, all $0$ or all $2$, and the sixth one is different. Tensoring $\rho$ with the sign shifts $\psi$ by $\two$, tensoring both $\kappa$ and $\rho$ with the sign changes nothing, and complex conjugation exchanges two components of $\kappa$. After this $\psi$ has one nonzero entry, and $\kappa$ is $(7|1|-)$ or $(7,1|-|-)$. These cases are covered by $111$ matrices, for $29$ representations $\rho$ with $\kappa=(7|1|-)$, for $8$ representations with $\kappa=(7,1|-|-)$, and for the three values of the entry. The matrices act on $W\otimes\rho$, where $W$ is the space of functions on the eight corners, with a twist in the first case; in the second case $W$ is the sum of $(7,1|-|-)$ and the trivial representation. The rotations about the axis of the distinguished face split such a matrix into four diagonal blocks of order $2\dim\rho\le7040$. For $109$ matrices the certified lower bound is $0.8$, and for two of them it is $0.6$. The two programs of the previous paragraph lead to the same list of $464$ combinations.

\appendix

\section{Computations and rounding errors}\label{app:round}

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{>{\raggedright\arraybackslash}p{2.6cm}>{\raggedright\arraybackslash}p{4.9cm}>{\raggedright\arraybackslash}p{3.2cm}>{\raggedright\arraybackslash}p{3.5cm}}
\toprule
Statement & Computation & Arithmetic & Second computation\\
\midrule
Lemma~\ref{lem:low} & seven matrices of order $12$ & exact (integers), Lean & our exact program\\
Section~\ref{sec:one}, $\Omega$ & $76$ shapes, all $s$ & exact & our program in floating point\\
Section~\ref{sec:one}, $(22,2)$ & matrices of order $276$, $4096$ characters $\psi$ and $s$ & floating point, Cholesky with residual & our program, with the matrices built in another way\\
\eqref{eq:general} & tables for $20\times22$ types of $S_8$; $588$ representations $\varepsilon$ & exact; sums of positive numbers in floating point & our program in floating point\\
Section~\ref{sec:marked} & $K_\gamma$ for $56$ shapes; $29$ pairs, linear programs & exact; dual vectors in floating point & our programs; direct matrices for some $\lambda$\\
\eqref{eq:tentwo} & local statements for $S_8$ & exact & Astra\\
Section~\ref{sec:centres} & moments for $76$ shapes & exact & our program\\
Section~\ref{sec:corners}, thresholds & three faces at a corner, four thresholds & floating point, error bounds & two programs, ours and Astra's\\
Section~\ref{sec:corners}, small cases & $4{,}960$ bounds & floating point, Cholesky & numerically, with the matrices built in another way\\
Section~\ref{sec:corners}, count & all $(\kappa,\rho,\psi)$ & floating point; exact near $\frac12$ & a second count, same list\\
Section~\ref{sec:corners}, direct & $111$ matrices, blocks of order $\le7040$ & floating point, Cholesky with residual & $27$ of them by full diagonalization\\
\bottomrule
\end{tabular}
\medskip
\caption{The finite computations. Astra and Neon are AI models that wrote their own programs. As a referee, Neon recomputed the decisive values with its own programs: the largest $K$ for $\Omega$, the largest value in \eqref{eq:general}, the $K_\gamma$ next to the bound, the largest linear program, \eqref{eq:tentwo}, the two largest values of Section~\ref{sec:centres} for a single line, the bound for $(22,2)$, and two small direct matrices. It checked the logs of the long computations for Section~\ref{sec:corners} but did not repeat them.}\label{tab:comp}
\end{table}

Let $\mathbf u=2^{-53}$ be the unit roundoff of double precision.

{\sloppy\emph{Sums of nonnegative numbers.} In \eqref{eq:general} the fractions $w_\varepsilon$ are quotients of integers, and $u(E,\nu,t,x_k)$ and $w_k$ are rounded up. All terms are nonnegative, and there are fewer than $10^5$ operations in each sum. So the relative error is below $3\cdot10^{-11}$; we add $10^{-9}$.\par}

\emph{Linear programs.} For a linear program $\max\{h\cdot\pi:A\pi=b,\ \pi\ge0\}$ whose variables consist of two groups with the sum $1$ each, every vector $y$ gives the upper bound
\[
  y\cdot b+\max_{j\in\mathrm I}\,(h-A^Ty)_j^++\max_{j\in\mathrm{II}}\,(h-A^Ty)_j^+ .
\]
We evaluate it for the vector $y$ that the solver returns. All numbers are below $100$ and a column has at most $27$ nonzero entries, so the error is below $10^{-9}$; we add $10^{-8}$.

\emph{Cholesky factorizations.} To prove $A\ge x$ for a Hermitian matrix $A$ we compute a factor $R$ of $A-x-10^{-6}$ and then the residual $e=\|A-x-10^{-6}-RR^*\|_F$. Then $A\ge x+10^{-6}-e-e'$, where $e'\le4(r+8)\mathbf u\,\|R\|_F^2$ bounds the error of the computation of $e$ for order $r$. For the matrices of order $276$ we have $e+e'\le3.1\cdot10^{-10}$, and for the $111$ direct matrices $e+e'\le2\cdot10^{-7}$. The errors of the entries change the matrices by less than $10^{-7}$ in norm. The $4{,}960$ bounds for small combinations are decimal numbers with four digits after the point, rounded down; Astra's program proves them by a Cholesky factorization with the shift $2\cdot10^{-7}$, and all its rounding errors together are below $6\cdot10^{-8}$.

\emph{Three faces at a corner.} Let $P_1,P_2,P_3$ be the three projections, and suppose that their sum has an eigenvalue at least $\ell=3-g$ with the unit vector $v$. Put $x_i=\|P_iv\|$. Then $x_i^2\ge\ell-2$, and there is a pair $i\ne j$ with $\operatorname{Re}\langle P_iv,P_jv\rangle\ge\frac{\ell-1}2x_ix_j$. So $\|P_jP_iv\|^2\ge\kappa_gx_i^2$ with $\kappa_g=(\frac{\ell-1}2)^2$. So $v$ has a definite overlap with the \emph{probe vectors}, the eigenvectors of $P_iP_jP_i$ with large eigenvalues. Apply a Chebyshev polynomial of $P_1+P_2+P_3$ to the probe vectors. It enlarges the component along $v$ by a known factor, so the norm of the result would be larger than a known bound. The program computes this norm and finds it below the bound. Hence there is no such eigenvector. The pair is not known in advance, so the test is made for all three pairs, for each of them in at least one order. As in \cite{Pod27c}, the proof rests on the second program, which was written by Astra from a statement of the claim. It has its own error analysis, which is valid for every $g$. Our program is an independent confirmation. For it the analysis in the file \texttt{ROUNDING.md} of the repository of \cite{Pod27c} applies. It proves $P_iP_jP_i\le a'P_i+ZZ^*$ for the probe vectors, which are the columns of $Z$, with $a'=0.7613$ for $g=0.25$ and $a'=\kappa_g-0.0042$ for the other three thresholds. So the squared overlap is at least $(\kappa_g-a'-10^{-5})(\ell-2)-6\cdot10^{-6}$. This is the column ``overlap at least'' of the following table. ``Required'' is the bound that the program uses, and ``accepted'' is the largest upper bound for the overlap that it computed in a case that it accepted.
\begin{center}\footnotesize
\begin{tabular}{cccccc}
\toprule
$g$ & $\ell$ & $\kappa_g$ & overlap at least & required & accepted\\
\midrule
$0.25$ & $2.75$ & $0.765625$ & $0.0032302$ & $0.00317$ & $0.0031698$\\
$0.28$ & $2.72$ & $0.7396$ & $0.0030108$ & $0.0029608$ & $0.0029604$\\
$0.31$ & $2.69$ & $0.714025$ & $0.0028851$ & $0.0028351$ & $0.0028346$\\
$0.34$ & $2.66$ & $0.6889$ & $0.0027594$ & $0.0027094$ & $0.0027093$\\
\bottomrule
\end{tabular}
\end{center}
The difference of at least $5\cdot10^{-5}$ between the fourth and the fifth column covers the rounding errors. With the bounds of either program the count of Section~\ref{sec:corners} is complete; for three equal characters $0$ or $2$ both counts use the table of \cite{Pod27c}.

\emph{The count.} The bounds are decimal fractions. Where \eqref{eq:worst} is within $10^{-9}$ of $\frac12$, the sum is evaluated in exact rational arithmetic.

\section*{Code}
The programs, tables, logs and Lean files, and the referees' programs, are available under the Apache License 2.0, and this text under CC~BY~4.0, at \url{https://github.com/dpodd/rubiks-cube-odd-n-spectral-gap}, archived as \href{https://doi.org/10.5281/zenodo.25953754}{doi:10.5281/zenodo.25953754}. One script repeats all final checks in about three minutes. The long computations for Section~\ref{sec:corners} are started separately, and their logs are included.

\section*{Use of AI tools and acknowledgements}
This work was done with substantial help from AI models, and the author takes responsibility for its content. The proofs, the programs, the Lean files and the text were produced by Claude (Anthropic, models Opus and Fable) working with the author. The proof of \eqref{eq:tentwo} and one of the two programs for three faces at a corner are due to Astra (OpenAI). Astra and a separate instance of Claude Fable refereed an earlier version of the proof. Neon (Google) refereed the complete version, recomputed the decisive numbers with its own programs and found no error in the argument. Their corrections are included. The proofs have not been checked by a human specialist.

Version 1.1 changes the presentation only: the introduction was rewritten, figures and tables were added, and some explanations were expanded, following a readability review by Claude Fable. The introduction now says that the joint turns act on the wings only; version~1.0 did not say this there, and on the centres $(2,2)$ they do not commute. The theorem, its proof and the numbers of all statements are the same.

\end{document}